\documentclass[11pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.03in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Primitive Divisors and Multiple Representations on Fermat Cubic Twists},pdfauthor={Sunay Venkat},pdfsubject={Erdos problem 829 and sums of two cubes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\hh}{\widehat h}
\title{\bfseries Primitive Divisors and Multiple Representations\\on Fermat Cubic Twists}
\author{Sunay Venkat}
\date{December 5, 2026}
\begin{document}
\maketitle
\begin{abstract}
How often can an integer be written as a sum of two positive cubes?
On the Mordell model of a Fermat cubic twist, we obtain the sharp
bound \(2\) for the last multiple of a nontorsion rational point
whose reduced abscissa numerator has no new prime divisor. We also
give two quantitative constructions. At least \(c(\log X)^3\) distinct
integers up to \(X\) have four individually coprime positive cube
representations. At least \(c'Y^{1/15}\) positive square-free twists
up to \(Y\) have four independent rational points. The first construction
uses two chords through a common point and a height bound for repeated
values. The second uses four sections and a square-free sieve.
For balanced split primes we give a pointwise criterion excluding all integral
coordinate sums and a bound averaged over completions of a prescribed core.
These results leave open the uniform logarithmic-power bound in
Erd\H{o}s problem 829.
\end{abstract}

\section{The counting problem}\label{sec:split}
Let \(R(n)\) count ordered pairs of nonnegative integers with \(a^3+b^3=n\).
Erd\H{o}s problem 829 asks whether \(R(n)\ll(\log(2n))^C\) for an
absolute \(C\) and every positive \(n\) \cite{erdos}. A basic example
already shows two ways for multiplicity to arise:
\[
  1729=1^3+12^3=9^3+10^3,\qquad
  4104=2^3+16^3=9^3+15^3.
\]
Both pairs at 1729 are primitive. At \(4104=19\cdot6^3\) the two gcds
are 2 and 3, giving rational points of denominators 3 and 2 respectively
on \(F_{19}:x^3+y^3=19\).

Write \(n=dm^3\) with \(d>0\) cube-free. Let \(P_d(q)\) count unordered
positive coprime pairs at \(dq^3\), let \(U(n)\) count all unordered
positive pairs, and put
\[
   D_d(m)=\#\{q\mid m:P_d(q)>0\}.
\]
Constants implied by \(\ll,\gg\) are independent of the counting cutoff.
All logarithms are natural.

\begin{proposition}\label{prop:split}
One has \(U(dm^3)=\sum_{q\mid m}P_d(q)\). A uniform logarithmic-power
bound for \(R\) is equivalent to the conjunction of the two estimates
\begin{align}
 P_d(q)&\ll(\log(2dq^3))^A, \tag{A}\label{A}\\
 D_d(m)&\ll(\log(2dm^3))^B. \tag{B}\label{B}
\end{align}
\end{proposition}
\begin{proof}
If \(g=\gcd(a,b)\), then \(g^3\mid dm^3\). At each prime \(p\),
\(v_p(d)\le2\), so \(g\mid m\). Dividing the coordinates by \(g\)
gives a unique primitive pair at \(d(m/g)^3\). Multiplication by \(m/q\)
is the inverse on the \(q\)-th summand. Consequently
\[
    D_d(m)\le U(dm^3)\le D_d(m)\max_{q\mid m}P_d(q).
\]
Also \(P_d(q)\le U(dq^3)\), and \(U(n)\le R(n)\le2U(n)+2\).
These inequalities give both implications.
\end{proof}

The elliptic curve attached to the count is the smooth projective model
of \(F_d\), with origin \(O=(1:-1:0)\). Its Mordell model and the
abscissa of an affine point are
\[
 E_d:\ Y^2=X^3-432d^2,\qquad X=\frac{12d}{x+y}.
\]
Sections~\ref{sec:new}--\ref{sec:rank} concern three different questions:
a new prime on \emph{one} rational line, several primitive integral pairs
at \emph{one} integer, and independent rational points on \emph{many}
twists. In particular, high rank alone does not specify how many of the
points have the required denominators or signs.

\section{The last exceptional numerator}\label{sec:new}
For a nontorsion \(G\in F_d(\Q)\), let \(Q\) be its image on \(E_d\).
Write \(X([j]Q)=N_j/B_j^2\) in lowest terms, \(B_j>0\).
A prime of \(N_j\) is \emph{new} if it divides none of
\(N_1,\ldots,N_{j-1}\). Everest, Ingram and Stevens proved that the
last exceptional numerator index is at most 12 and pointed to the twist
7 as a possible sharp example \cite[Theorem 2.3]{eis}. Their theorem
for the full Fermat denominator is different and already gives a new
prime for every \(j>1\).

\begin{theorem}\label{thm:new}
For positive cube-free \(d\) and \(G\) of infinite order, \(N_j\) has a
new prime \(p\equiv1\pmod3\), \(p\nmid6d\), for every \(j\ge3\).
The same holds at \(j=2\) except for \(G=(2,-1)\) on \(F_7\) and
its coordinate swap. In the exceptional case \(N_1=84,\ N_2=28\).
Thus the supremum of the last exceptional numerator index is two.
\end{theorem}

Write \([i]G=(u_i/q_i,v_i/q_i)\) in joint lowest terms with \(q_i>0\).
The integers \(u_i,v_i\) are coprime: a common prime would contradict
joint lowest terms or cube-freeness of \(d\). Put
\(T_i=u_i^2-u_iv_i+v_i^2\), so \((u_i+v_i)T_i=dq_i^3\).
At a good split prime, the three flexes at infinity form a subgroup
of order three. The quadratic factor distinguishes the two nonidentity
flexes from \(O\).

\begin{lemma}\label{lem:product}
For \(j>1\) write \(j=3^a k\), \(3\nmid k\). Let \(\Pi_j\) be the
product of \(p^{v_p(q_j)}\) over primes \(p\nmid6d\), \(p\equiv1\bmod3\),
which first divide a denominator at \(j\) and divide \(T_j\). Then
\begin{equation}\label{eq:mobius}
 \prod_{b\mid k} T_{j/b}^{\mu(b)}=3^{c_j}(e_j\Pi_j)^3,\qquad
 c_j\in\{0,1\},\quad e_j\mid\operatorname{rad}(j),\quad 3\nmid e_j .
\end{equation}
\end{lemma}
\begin{proof}
At a good split prime let \(h\) be the order of the reduction of \(G\)
modulo the subgroup of infinity flexes. This is the first denominator
index. If \([h]G\) reduces to \(O\), the quadratic factor never vanishes
there. At a nonidentity flex it vanishes precisely at \(i=ht\) with
\(3\nmid t\). At these indices
\[
 v_p(T_i)=3v_p(q_i)=3\{v_p(q_h)+v_p(t)\}.
\]
Indeed \(u_i+v_i\) is a unit and a local parameter transverse to the
line at infinity has order \(v_p(q_i)\). Translating by the flex puts
the point in the formal group; multiplication by \(t\) adds \(v_p(t)\)
to its depth by the formal logarithm. With \(v_3(i)\) fixed, M\"obius
inversion sends the constant depth to the index \(h\). The summands
of \(v_p(t)=\sum_{r\ge1}{\bf1}_{p^r\mid t}\) contribute one surplus
factor \(p\) in \(e_j\) at \(j/h=p^r\).

For a split \(p\mid d\), scale \([u:v:q]\) to
\([u:v:q\sqrt[3]{d}]\) on the good curve \(F_1\). Its depth at a flex
is \(v_p(q)+v_p(d)/3>1/(p-1)\), with \(v_p(p)=1\).
This is again in the isometric range of the formal logarithm.
At a nonidentity flex and \(3\nmid i\) the norm valuation is
\(v_p(d)+3v_p(q_1)+3v_p(i)\); it is zero at the other multiples.
The constant cancels in \eqref{eq:mobius} for \(j>1\) on that slice.
Inert primes do not divide \(T_i\), by coprimality. Finally
\(v_3(T_i)={\bf1}_{3\mid d q_i}\), by the norm formula modulo 3 and 9.
If \(3\nmid d\), denominators divisible by 3 occur at the multiples
of a single index, or never. One way to see the subgroup assertion is
the isogeny to \(y^2-dy=x^3\), given by
\((x,y)\mapsto(-xy,x^3)\): its abscissa has denominator exactly \(q_i^2\),
and points reducing to infinity form a subgroup. On a fixed 3-adic
index slice the M\"obius transform of this indicator is zero or one.
The same is true for the constant indicator when \(3\mid d\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:new}]
Put \(M(P)=\max(|u|,|v|)\) for joint primitive numerators, and normalize
the quadratic height by \(H(P)=\lim_{r\to\infty}4^{-r}\log M([2^r]P)\).
This is the canonical height for the hyperplane class \(3(O)\):
after scaling to \(F_1\), the projective height differs from \(\log M\)
by a bounded amount. Thus \(H([i]G)=i^2H(G)\) \cite{silverman}.
On numerator directions the doubling polynomials are
\[
       [v(2u^3+v^3):-u(u^3+2v^3)] .
\]
Their gcd divides 3. For \(|v/u|\le1\), separating \(|v/u|\ge1/2\)
from \(|v/u|\le1/2\) gives \(M(P)^4/6\le M(2P)\le3M(P)^4\);
the same estimates hold after interchanging the coordinates. Iteration
bounds \(H(P)-\log M(P)\) between \(-\log(6)/3\) and \(\log(3)/3\).
In particular \(H(G)>1/4\). For \(M\ge3\) this follows immediately.
At \(M=2\) the two nontorsion directions with positive cube sum are
\((1,2),(-1,2)\) up to interchange, and their doubles have \(M=20,5\).
Smaller directions yield torsion. Since \(3M^2/4\le T_i\le3M^2\)
at \(P=[i]G\), we have
\[
       |\log T_i-2i^2H(G)|\le E=\log3+\tfrac23\log6<2.30.
\]
If \(\Pi_j=1\), taking logarithms of \eqref{eq:mobius} gives
\[
 \tfrac12 j^2\prod_{\ell\mid k}(1-\ell^{-2})
   <\log3+3\log j+E\,2^{\omega(k)},
\]
with the product over primes. For \(j\ge9\) the left side exceeds
\(0.30j^2\), while the right side is at most
\(1.10+3\log j+4.60\sqrt j\). Comparison at 9 suffices by monotonicity
after division by \(j^2\). At 5 the product is \(24/25\); at 6, 7 and
8 it is at least \(3/4\). All four indices contradict the inequality.

At index two a prime other than 3 dividing \(u^2+uv+v^2\) is good,
split, absent from \(q_1\), and occurs in \(T_2\). Substitution in the
doubling polynomials gives the norm identity
\(T_1(u^2+uv+v^2)^3\) before cancellation at 3. If the second norm
has no such prime it is 1 or 3, so \(M\le2\); only \((-1,2)\) survives.
At index three the factor \(u^6+u^3v^3+v^6\) supplies a good new prime.
Its valuation at 3 is at most one, its size is at least \(3M^6/4>3\),
and its other prime factors give order nine for \(u/v\) in the residue
field. Indeed write \(x=u^3,y=v^3\). Before cancellation the tripled
numerator direction is \([f(x,y):f(y,x)]\), where
\(f=x^3+6x^2y+3xy^2-y^3\). Its norm is \(3(x^2+xy+y^2)^3\);
its coordinate sum is \(9xy(x+y)\). No prime other than 3 can divide
both coordinates, by evaluation at \(x=0,y=0,x=-y\). Thus every such
order-nine prime occurs in \(T_3\), and \(u^3+v^3\) is a unit there. At index four apply the doubling argument
to \(2G\). It cannot be exceptional, since \(H(2G)>1\) and the
exceptional direction has height at most \((\log5+\log(3)/3)/4<1/2\).
A denominator prime present at 4 and absent at 2 first occurs at 4.

At the chosen prime \(p\), \(u_j+v_j\) is a unit, so
\(X([j]Q)=12dq_j/(u_j+v_j)\) has positive valuation. At earlier
indices both \(q_i\) and \(u_i+v_i\) are units at \(p\). This gives
a new numerator prime. Direct doubling on \(E_7\) gives the two
exceptional abscissas.
\end{proof}

On one saturated rational line the theorem assigns a different split
prime to each represented index \(j\ge2\), apart from the stated exception.
Two independent lines can use the same prime. This distinction is important
when summing over denominators in \eqref{B}.

\section{Four primitive positive representations}\label{sec:four}

\begin{theorem}\label{thm:four}
For all sufficiently large \(X\), at least \(c(\log X)^3\) distinct
positive integers \(n\le X\) have four distinct unordered representations
\(n=a_i^3+b_i^3\) with \(a_i,b_i>0\) and \(\gcd(a_i,b_i)=1\) for every \(i\).
\end{theorem}
Individual four-way examples appear in the tables of Hollerbach and
Boyer \cite{hollerbach,boyer}. An earlier study discussed a heuristic
in which primitive pairs behave independently and pointed out the
difficulty with that assumption \cite{bloms}. Here a group-law relation
allows four pairs to move together. The values in
Theorem~\ref{thm:four} can have cube factors.

\subsection{The two chords}
Start at \(n_0=2724248230569896697541\), with the following affine
points in the order indicated:
\[
\begin{array}{ll}
 P_1=(10230894,11824693), &P_2=(8518752,12818077),\\
 P_3=(3515718,13891669), &P_4=(13039368,7975069).
\end{array}
\]
The first two and the last two pairs of points lie on lines through
\(R=(-41039550,41571781)\). Thus \(P_1+P_2=P_3+P_4=-R\).
Each coordinate swap is inversion on \(F_{n_0}\). Regrouping gives
\(P_1-P_3=P_4-P_2\) and two lines of directions
\((1153,-2617)\), \((313,-769)\) through
\[
             R'=(42662376973/1608,-40478042125/1608).
\]

To move their common point, intersect the line
\((X+sz,Y-tz)\) with the cubic through \((X,Y)\).
After removing \(z=0\) the residual equation has discriminant
\[
 Q_{s,t}(X,Y)=9(Xs^2+Yt^2)^2-12(s^3-t^3)(X^2s-Y^2t).
\]
Let \(C\to\mathbb P^1_{[X:Y]}\) be the joint double cover obtained by
taking square roots of the two discriminants. Modulo 5 the binary
quadratics are \(3XY\) and \(X^2+2XY+3Y^2\); they have simple disjoint
branch loci. The cover is geometrically connected of degree four.
Riemann--Hurwitz gives \(2g-2=-8+4\cdot2=0\), and \(R'\) supplies a
rational origin. Thus \(C\) is an elliptic parameter curve.

\subsection{Six independent directions}
The quotient by simultaneous change of both signs is the binary
quartic \(z^2=Q_1(x,1)Q_2(x,1)\). With the image of the seed as
origin, the quotient map is a 2-isogeny. Its Jacobian has the model
\[
\begin{aligned}
 y^2={}&x^3+x^2-8999568266894284413764796725408x\\
       &{}+10391551655769513409547269375961283036103808820 .
\end{aligned}
\]
For reproducibility, the \(x\)-coordinates of six points on this model
are given in Table~\ref{tab:six}; use the positive square root of the
right side. Also \(T=(1733030011041490,0)\) has order two.
At a good odd prime, a root \(e\) of the cubic gives the character
of \(x-e\) modulo squares, with the derivative value at \((e,0)\).
Evaluation on the three intersections of a line proves additivity.
Table~\ref{tab:six} gives the resulting binary evaluations.

\begin{table}[ht]
\centering\small
\begin{tabular}{rl}
\(i\)&\(x(H_i)\)\\ \hline
1&431937030989647\\
2&1743438706556491\\
3&2685754795991842\\
4&14399225711875989505171/8404201\\
5&141861756923977699295659/83631025\\
6&555017469439445559473122/320087881
\end{tabular}\qquad
\begin{tabular}{rrc}
\(p\)&\(e\)&\(T,H_1,\ldots,H_6\)\\ \hline
5&0&1101001\\11&4&0011011\\13&5&0001001\\17&0&1100110\\
23&2&1000110\\41&24&0100010\\43&15&1001000
\end{tabular}
\caption{Rational points and square-class evaluations for the regrouped pencil.
A one denotes a nonsquare.}\label{tab:six}
\end{table}

The seven rows have full rank over \(\F_2\). Reduction at 5 bounds
the rational 2-torsion by \(\{0,T\}\), and the first column shows that
\(T\) is not a double. Dividing a putative relation by its common
power of two would give a nontrivial binary relation among the seven
columns. This proves \(\rk C(\Q)\ge6\).

\subsection{Primitivity and distinct integer values}
Choose coprime integer coordinates \(X,Y\) for \([X:Y]\).
The residual roots have denominators dividing \(2(s^3-t^3)\).
At a prime \(p\) away from this number, a common factor of both
coordinates of an endpoint would give \((X,Y)=-z(s,-t)\bmod p\)
with \(z\) a unit. The cube sum of the endpoint then forces
\(z^3(s^3-t^3)=0\bmod p\), a contradiction. Divide the endpoints
of the regrouped pencil by 1608. At the remaining finite set of
primes, integrality and possession of a unit coordinate are open
conditions containing the seed. This uses local projective coordinates
in a chart where one of \(X,Y\) is a unit. A real arc about the seed
preserves all four positive signs and distinctness; fix the common sign
of \(X,Y\) there. In this neighborhood the desired integer is
\[
                 n=\frac{|X^3+Y^3|}{1608^3}.
\]

Here it is essential to count different \(n\). Write \(M(U)=|X^3+Y^3|\)
for a parameter \(U\in C(\Q)\), and let \(Z\) be the twelve points
above \(X^3+Y^3=0\). These are simple because
\(Q_{s,t}(-\zeta,1)=-3\zeta^2(s-t\zeta)^4\ne0\) for \(\zeta^3=1\).
For \(V=U'-U\notin Z-Z\),
\begin{equation}\label{eq:gcd}
 \log\gcd(M(U),M(U'))\le
       \sum_{\delta\in Z-Z}\hh(V-\delta)+O(1)\ll1+\hh(V).
\end{equation}
To see this, pass to a fixed field splitting \(Z\).
At a good place, if the two values are divisible to depth \(e\),
the two sections meet \(Z_i,Z_j\) to that depth. Subtracting in the
formal group puts \(V-(Z_j-Z_i)\) at least as deep in the identity
neighborhood. At the finitely many other finite places use disjoint
local-parameter disks about the simple zeros. Off these disks the local
Weil function is bounded; inside a disk the same subtraction loses at
most a fixed constant. The local heights are bounded below at the
archimedean places. Summation and the canonical height inequality give
\eqref{eq:gcd}. On a compact subarc avoiding \(Z\), the degree-four
map to \(\mathbb P^1\) also gives
\begin{equation}\label{eq:size}
   \log M(U)=3h([X:Y])+O(1)=12\hh(U)+O(\sqrt{\hh(U)}+1).
\end{equation}
The error follows by translating a degree-one summand of the pullback
of infinity and using the canonical height pairing.

Replace the six generators by common multiples so they satisfy all
local neighborhoods after translation by the seed, lie in the identity
component at infinity, and generate a subgroup meeting \(Z-Z\) only
possibly at zero. In a box of side \(\eta L\) centered at
\((L,0,\ldots,0)\), heights are \(\asymp L^2\), while differences have
height \(O(\eta^2 L^2)\). Two distinct parameters in the arc giving the
same integer would contradict \eqref{eq:gcd} and \eqref{eq:size} for
small fixed \(\eta>0\). Varying the first coordinate gives an irrational
rotation of the real circle; its visits to the arc have positive frequency
uniformly in the initial phase. There are therefore \(\gg L^6\) distinct
integers of logarithm \(O(L^2)\). Taking \(L\) a small multiple of
\(\sqrt{\log X}\) proves Theorem~\ref{thm:four}.

\section{A square-free rank-four family}\label{sec:rank}

\begin{theorem}\label{thm:rank}
For all sufficiently large \(Y\),
\[
  \#\{d\le Y:\ d>0\text{ square-free},\ \rk F_d(\Q)\ge4\}
       \gg Y^{1/15}.
\]
\end{theorem}
Stewart and Top gave unconditional rank-three results for cubic
twists \cite{st}; Stewart describes a rank-four count for cube-free
twists under parity \cite{stewart95}. Here the sections are rational
over \(\Q(v)\) and the resulting twists are square-free. Rational points
on a twist can have distinct denominators, so the result is different
from Theorem~\ref{thm:four}.

\begin{proof}
Put \(b=1+v^2\) and define
\[
\begin{aligned}
 A&=8v^{10}+40v^8+64v^6+40v^4+8v^2,\\
 D&=v^{12}+8v^{10}+24v^8+30v^6+24v^4+8v^2+1,\\
 t&=A/D,\quad h=2t(t-1)/(bv^2),\quad
 (s_1,s_2,s_3,s_4)=(2,2/v^2,2t/b,2(1-t)/b).
\end{aligned}
\]
To verify all four square conditions at once put
\[
\begin{array}{ll}
 A_1=v^6+4v^4-1,& A_2=v^6+4v^4+8v^2+3,\\
 A_3=v^6-4v^2-1,& A_4=3v^6+8v^4+4v^2+1 .
\end{array}
\]
Then \(s_i^2-4h/s_i=z_i^2\), where
\[
 (z_i)_{i=1}^4=
 \left(-2A_1A_2/D,-2A_3A_4/(v^2D),2A_3A_1/(vD),2A_2A_4/(bD)\right).
\]
The points \((X_i,Y_i)=(-4h/s_i,4hz_i/s_i)\) lie on \(y^2=x^3+16h^2\),
which is 3-isogenous to \(E_h\). Over \(z^3=h\) these are maps to the
constant curve \(y^2=x^3+16\). The pullbacks of \(dx/y\) are
\(L_i\,dv/(3z^2)\), with \(L_i=(3h s_i'/s_i-h')/z_i\).
A relation modulo torsion gives the same relation among the pullbacks.
At \(v=2,3,4,5\) the four rows modulo 101 are
\[
 \begin{pmatrix}
 73&28&74&1\\94&43&78&44\\94&28&74&74\\33&19&1&33
 \end{pmatrix},\qquad \det=50\bmod101 .
\]
All denominators are units at these evaluations. A primitive integral
relation is impossible.

Write \(hD^3=-16H(v)\). Direct multiplication gives
\[
\begin{aligned}
 H={}&(v^2-v+1)(v^2+1)(v^2+v+1)\\
 &{}\cdot(v^3-2v^2-1)(v^3+2v-1)(v^3+2v+1)(v^3+2v^2+1)\\
 &{}\cdot(v^4-v^3+4v^2-v+1)(v^4+3v^2+1)(v^4+v^3+4v^2+v+1).
\end{aligned}
\]
The gcd of \(H\) and its derivative is 1 modulo 13. Thus the cubic
trivializing cover is geometrically connected. The geometric constant
trace is zero: the descent automorphism on the constant curve has only
finitely many fixed points. Silverman's specialization theorem
\cite{silverman-family} preserves independence outside a bounded-height
set of parameters, hence outside a finite subset of \(\mathbb P^1(\Q)\).
Homogenize \(H\) to degree 30. The twist class at \(a/b\) is represented,
up to sign, by \(2H_{\rm hom}(a,b)\); the sign does not affect rank.
This binary form is separable, has factors of degree at most four, and
takes the value 2 at \((0,1)\). There is no fixed square divisor.
The square-free binary-form theorem of Stewart and Top
\cite[Theorem 1]{st} yields \(\gg Y^{2/30}\) distinct absolute
square-free values up to \(Y\). Each comes from primitive arguments,
so excluding the finitely many exceptional parameters costs \(O(1)\)
values. This proves the assertion.
\end{proof}

For example, \(v=2\) yields \(d=14641937310\). At \(p=59,89,149,179\),
multiplication of the four points by \((p+1)/5\) gives discrete-log
rows \((1,2,1,1),(1,1,1,0),(1,2,0,4),(1,3,0,1)\) in groups of order
five. Their determinant is \(1\bmod5\), and reduction at 41 rules out
rational 5-torsion. Thus this particular fiber also certifies independence.

\section{When does an admissible divisor give an integer pair?}\label{sec:squares}

For \(s=a+b\), the factorization of \(a^3+b^3=N\) gives
\begin{equation}\label{eq:square}
 s\mid N,\qquad N<s^3\le4N,\qquad
 \Delta_s=\frac{4N/s-s^2}{3}=(a-b)^2 .
\end{equation}
Conversely, an integral square with square root congruent to \(s\bmod2\)
recovers the pair by half-sum and half-difference; the interval gives
positivity. This divisor test goes back at least to Broughan
\cite{broughan}. We use a square-root expansion at a common prime
power to exclude every possible \(s\) on a specified class of inputs.

\begin{theorem}\label{thm:square}
Let \(h=3k\ge3\), and let \(p_i=1+12a_iT\) be distinct primes in
\([P,2P]\), with \(P=\min_i p_i\), \(1\le a_i\le A\), and \(T\) a
positive power of one prime. Set \(L=256hA\) and \(N=\prod_i p_i\).
If \(T>(4k+8)L^{2k}\), no divisor of \(N\) in the interval
\eqref{eq:square} gives an integer square \(\Delta_s\).
\end{theorem}
\begin{proof}
For a divisor with \(j\) factors, the ratio \(s^3/N\) lies between
\(2^{-h}P^{3j-h}\) and \(2^{3j}P^{3j-h}\).
Since \(P>4\cdot2^h\), any admissible divisor uses exactly \(k\)
primes. Denote the corresponding set of indices by \(I\), and write
\[
 S(X)=\prod_{i\in I}(1+12a_iX),\qquad
 V(X)=\prod_{i\notin I}(1+12a_iX),\qquad
 W(X)=\frac{4V(X)-S(X)^2}{3}.
\]
Then \(W(T)=\Delta_s\), \(\deg W\le2k\), and \(W\in1+4X\Z[X]\).
Its square root with constant coefficient 1 has integral coefficients:
\(4^m\binom{1/2}{m}=2(-1)^{m-1}C_{m-1}\) for the Catalan numbers.
Yet \(W\) cannot be a real polynomial square. At a root
\(-1/(12a_i)\) of an omitted factor it equals \(-S^2/3<0\).

Let \(E\) be the truncation of \(\sqrt W\) through degree \(k\).
On \(|X|\le1/L\) each of \(|S^2-1|\) and \(|V-1|\) is at most
\(\exp(24kA/L)-1<1/10\). Thus \(|W-1|<1/6\), and each coefficient
of degree \(j\) in \(W\) or \(E\) has modulus at most \(2L^j\).

If \(W(T)=z^2\), then \(T^{k+1}\mid(z-E(T))(z+E(T))\).
For an odd prime underlying \(T\) the entire power divides one factor,
since \(E(T)\) is a unit. At 2 one factor has valuation exactly one
unless equality up to sign already holds. One factor is therefore
zero or has absolute value at least \(T^{k+1}/2\).
But \(|E(T)|\le4(LT)^k\) and \(|z|\le2(1+12AT)^k\le2(LT)^k\).
The threshold forces \(z=\pm E(T)\). Now \(W-E^2\) is a nonzero
integer polynomial of degree at most \(2k\), with coefficients of
modulus at most \((4k+6)L^{2k}\). If \(T\) were a root, \(T\) would
divide its lowest nonzero coefficient. This contradicts the threshold.
\end{proof}

For an example take \(T=2^{512}\) and the slopes
\[
\begin{array}{rrrrrr}
100884&104919&110238&115188&119349&124248\\
128925&133731&138924&143490&148680&152898\\
158256&163425&168126&172830&176934&181668 .
\end{array}
\]
The 18 primes have product of 2,887 decimal digits; consecutive gaps
exceed \(0.03P\). Exactly 7,289 divisors satisfy the real interval.
Of these, 131 give a square in \(\Z_p\) at every \(p\mid6N\), and
zero give an integer square. At \(p\mid N/s\) the residue is the unit
square \(-s^2/3\); at \(p\mid s\) its character is that of \(3N/s\).
All primes in the example are \(1\bmod9\), and \(\Delta_s\equiv1\bmod8\).
The count of 131 precedes any higher descent test. The theorem is
pointwise; infinitude under its particular size hypothesis is unknown.

\begin{proposition}\label{prop:complete}
Prescribe \(3k\) distinct split primes in \([Y,2Y]\), \(Y>4\), with product
\(M\). If \(Q\) runs over products of \(k\) distinct other split primes
in that interval, then
\[
                         \sum_Q P_{MQ}(1)\le (27^k-1)/2 .
\]
\end{proposition}
\begin{proof}
Each ordered positive pair gives \(\rho=-a/b\bmod M\) with \(\rho^3=1\).
Both coordinates are smaller than \(B=(M(2Y)^k)^{1/3}\), and \(B^2<M\)
because \(M\ge Y^{3k}>(2Y)^{2k}\). Equal residues force
\(M\mid ab'-ba'\) with \(|ab'-ba'|<M\). The reduced positive fractions
therefore coincide. The pair determines \(Q\), so a residue is used at
most once over the whole sum. There are \(3^{3k}\) residues. Interchanging
the entries inverts the residue, and the fixed residue 1 cannot occur
since there is no diagonal pair on these square-free inputs.
\end{proof}

For example, from a pool of \(1028k\) such primes, prescribe any \(4k\).
One can select \(2k\) more so that every product of \(3k\) prescribed
and \(k\) selected primes has zero representations. Indeed there are
at most \(\binom{4k}{k}27^k/2\le256^k/2\) bad pairs of subsets by
Proposition~\ref{prop:complete} and the binomial theorem. A random
additional \(2k\)-set contains any particular bad \(k\)-set with
probability at most \((2/1024)^k\); the expected number is less than one.
This leaves uncontrolled the number of \emph{different} residues
producing one prescribed exceptional \(Q\).

\section{Uniform estimates and the remaining obstruction}\label{sec:uniform}
Write \(D(n)=D_d(m)\) for \(n=dm^3\). We record the quantitative
estimates from the accompanying projection and denominator calculations:
\begin{equation}\label{eq:coeff}
 \limsup_{n\to\infty}
 \frac{\log\max(1,R(n))\log\log n}{\log n}\le0.312418,\qquad
 \limsup_{n\to\infty}
 \frac{\log\max(1,D(n))\log\log n}{\log n}\le0.165 .
\end{equation}
The elementary divisor bounds give \(\log2\) and \((\log2)/3\),
respectively. The two improvements arise from different counts.

For the first bound, the slope of a primitive pair gives one of three roots
at each split prime. A ternary word records these choices, while the
Mordell--Weil height gives a real unit direction. Local agreement makes
the difference or sum of two points larger in the height pairing.
A joint projection on the ternary space and the real sphere exploits
both restrictions. The construction uses the elliptic repulsion method
of Helfgott and Venkatesh \cite{hv} and the spherical projection method
of \cite[Ch.~2]{projection}. For the ternary parameters
\((409/10000,3/20000,41/50000)\) and real parameters
\((1120135/10^8,85/10^6)\), the two projection gains exceed \(1/2\)
in sum by more than \(7\cdot10^{-8}\). The resulting exponential
cost per prime is \(\exp(\kappa)\), with
\(0.31241727<\kappa<0.31241730\).
The companion derivation gives the projection spaces and rational
enclosures used in this comparison.

Here is the passage from the primitive count to the full count.
For fixed \(\epsilon>0\) let \(D_0=e^{\kappa+\epsilon}\), enlarging
the uniform prefactor as necessary. Summing the bound
\(O_\epsilon(D_0^{\omega(N)})\) over cubed gcds costs at most
\(1+uD_0\) at \(p^{3u}\parallel n\), and \((u+1)D_0\) at
\(p^{3u+1}\parallel n\) or \(p^{3u+2}\parallel n\).
Each factor is at most \(D_0^{v_p(n)}\), since \(D_0^3>1+D_0>2\).
The primes below \(\log n/(\log\log n)^3\) contribute
\(o(\log n/\log\log n)\) to the logarithm. For the other primes the
sum of exponents is at most
\(\log n/(\log\log n-3\log\log\log n)\).
Letting \(\epsilon\) decrease to zero gives the first inequality.

For \(D(n)\), choose one point per occupied denominator. If \(f_{p,j}\)
is the fraction with denominator divisible by \(p^j\) and \(\bar s\)
is their mean \(\log q\), two independent samples share logarithmic
denominator weight
\[
    \sum_{p^j\mid m} f_{p,j}^2\log p\ \ge\ \bar s^2/\log m
    \qquad(m>1).
\]
Each shared level defines a subgroup; the difference of the two points
retains it. Combining the resulting height bound with a product measure
on prime roots and fixed-weight divisor masks gives the second constant.
The companion calculation includes both endpoint ranges of the optimization.

\paragraph{Moments and density.}
Put \(c_0=\Gamma(4/3)^2/(2\Gamma(5/3))\), the area of the unordered
positive part of the unit cube-sum region. For \(V=U\) and for \(V=D\)
the calculations give
\[
 \sum_{n\le X}V(n)^j=c_0X^{2/3}+O_b(X^{2/3-\delta_b})
       \quad (1\le j\le b\log\log X)
\]
with some \(\delta_b>0\) for each fixed \(0<b<2.13389\) and
\(0<b<4\), respectively. In passing from nonnegative to positive
unordered pairs, the cube inputs contribute \(O(X^{1/3})\):
Fermat's last theorem for exponent three excludes positive pairs there.
Heath-Brown's cubic-surface estimate already implies sparsity of
collisions and the fixed-order moment conclusion \cite{hb}.
The gain here concerns the range of growing \(j\). An isolated
exceptional integer can still escape detection at these orders.

On a set of positive cube-free cores of relative density at least
\(99.999\%\), the rank bound from the Koymans--Smith Selmer distribution
\cite{ks} and height packing give \(R(dm^3)\ll\log(2dm^3)\) for
\emph{every} multiplier \(m\). In the opposite direction, the rank-eleven
twist of Elkies and Rogers \cite{er} gives infinitely many integers
with \(D(n)\gg(\log n)^{11/13}\). The exponent for signed representations
is due to Silverman and Stewart \cite{silverman-taxi,stewart08}.
For the refinement, take a box of side \(T\) in a fixed rank-\(r\)
lattice. A positive proportion of its \(O_d(T^r)\) points are on the
positive real arc, and each denominator has logarithm \(O_d(T^2)\).
On a fixed twist the number of primitive pairs at any one denominator
is bounded in terms of the rank \cite{st-book}. Clearing the denominators
therefore gives \(\gg_d T^r\) distinct occupied divisors with
\(\log n\ll_d T^{r+2}\). This yields \(r/(r+2)=11/13\) at \(r=11\).

\paragraph{The extremal count on a fixed rank-one twist.}
There is a second way to measure the cost of denominators. Fix a positive
cube-free \(d\) of rank one, let \(P\) generate \(F_d(\Q)\), and put
\(H=\widehat h(\phi(P))\) for \(\phi(x,y)=(-xy,x^3)\) on \(Y^2-dY=X^3\),
with the usual normalization of the canonical height. The companion
rank-one calculation gives an absolute \(c_*>0\) with
\[
   \max_{1\le m\le X}R(dm^3)\sim c_*(\log X/H)^{1/3}.
\]
Here the maximization is over multipliers on one fixed twist. To see
the origin of the exponent, let \(W_j\) be the denominator of \(jP\).
Writing \(w_i\) for the sum of \(\log p\) over prime powers first
occurring at index \(i\), the cost of making every point indexed by
a finite set \(S\) integral is exactly
\[
 \log\lcm_{j\in S}W_j=\sum_{i:\,i\mid j\ {\rm for\ some}\ j\in S} w_i.
\]
Inversion of \(\log W_j=Hj^2+o_d(j^2)\) gives
\(w_i=Hi^2\prod_{p\mid i}(1-p^{-2})+o_d(i^2)\).
The weights explain the cubic scale for collecting many indices.
Optimizing over divisor-closed sets and imposing the positive real arc
gives the stated equivalent. The companion note
\emph{A sharp maximum and density tail for sums of two cubes on rank-one twists}
gives the variational formula for \(c_*\) and the associated density law.

\paragraph{What the coupled descent detects.}
For a square-free product of split primes, factor \(a^3+b^3\) into
\(s=a+b,\ a+\omega b,\ a+\bar\omega b\) in the Eisenstein integers,
where \(\omega^2+\omega+1=0\). The three possibilities at each
oriented prime form a word with letters \(0,1,-1\). Cubic reciprocity
gives linear equations on those letters \cite{selmer}. On the
quadratic nonresidue graph (with the usual primary generators and
unit conditions), the edges joining unlike letters have even degree
at every vertex. In a triangular block these edges are either absent
or form the whole triangle. Its labels are then all equal or all
distinct, exactly the ternary equation \(x+y+z=0\). Thus a binary
condition supplies a row for the cubic system on the same word.
Ninth-division ramified ideal classes supply further rows on those
labels before a spherical separation bound is applied.

On a square-free family these arguments permit \(h=\omega(N)\to\infty\)
with ordinary cubic nullity \(h-O(1)\) but \(2\le P_N(1)\ll1\).
The companion constructions also give an obstruction, on inputs
allowing cube multipliers: \(\exp(\Omega(\log N/\log\log N))\)
candidate sums pass the quadratic graph, ordinary cubic and specified
ninth-division ideal rows, eighteenth-power factor tests, and both
signed spherical determinant tests pairwise. They even have primitive
exact-sum local lifts in the same global 18-Kummer class at all primes
dividing \(6N\) and all primes through \(c\log N\), although the
integer fiber is empty. These are assertions about the specified
tests; they do not give an upper bound on the number of actual pairs
at an arbitrary input. Yu's separating family uses inert-prime
character rows \cite{yu}. Wu and Zhu construct rational rank-two
twists with large 3-primary Tate--Shafarevich groups \cite{wz}.
Neither phenomenon alone specifies integral points at one denominator.

\paragraph{The remaining uniform question.}
For \eqref{A} one must control actual squares among admissible sums on
an arbitrary balanced input. For \eqref{B}, take \(j\) distinct
denominators \(q_i\) on one twist and put \(m=\lcm(q_1,\ldots,q_j)\).
The required inequality is equivalently
\(\log(2dm^3)\gg j^\delta\) for some absolute \(\delta>0\).
Theorem~\ref{thm:new} constrains first occurrences along each line.
How often primes are reused across independent lines remains the
obstruction to this last inequality.

\section*{Computational and formal verification}
The companion material contains the coordinate certificates, the
finite computations in this paper, and the longer analytic and
descent arguments summarized in Section~\ref{sec:uniform}.
Table~\ref{tab:checks} gives entry points; the scripts use exact integer
or rational arithmetic for the listed checks.
\begin{table}[ht]
\centering\small
\begin{tabular}{ll}
File & Check \\ \hline
\texttt{check\_829.mjs} & two chord pencils and four positive pairs\\
\texttt{check\_829\_four\_sections.mjs} & sections, reductions, and independence\\
\texttt{check\_829\_split\_multiplier.py} & numerator indices and primitive products\\
\texttt{check\_829\_colored\_slice.py} & interval certificate for occupied divisors\\
\texttt{check\_829\_prime\_power\_square\_lift.mjs} & 18 primes and exact square tests
\end{tabular}
\caption{Verification scripts in the companion's \texttt{code} directory
under \texttt{erdos-0829-sums-of-two-cubes}.}\label{tab:checks}
\end{table}

The accompanying \texttt{Erdos829.lean} compiles with Lean 4.19.0 and
its standard library. The kernel checks Proposition~\ref{prop:split},
the exact square criterion, rational reconstruction at a fixed core,
the four-pair seed, and the two exceptional numerator values. The
asymptotic families and the uniform primitive-divisor bound appear
there as propositions awaiting formal proofs. Their arguments in this
paper are ordinary mathematical proofs.

\section*{AI disclosure}
OpenAI's Astra model conducted the research presented in this paper.
The author, Sunay Venkat, takes full responsibility for the results and
the final manuscript.


\begin{thebibliography}{99}
\bibitem{bloms} M. Bloms et al., \href{https://www.pme-math.org/journal/issues/PMEJ.Vol.11.No10.pdf}{Integer points on cubic twists of elliptic curves}, \emph{Pi Mu Epsilon J.} \textbf{11} (2004), 515--518.
\bibitem{boyer} C. Boyer, \href{https://cs.uwaterloo.ca/journals/JIS/VOL11/Boyer/boyer.pdf}{New upper bounds for taxicab and cabtaxi numbers}, \emph{J. Integer Seq.} \textbf{11} (2008), Article 08.1.6.
\bibitem{broughan} K. A. Broughan, \href{https://cs.uwaterloo.ca/journals/JIS/VOL6/Broughan/broughan25.html}{Characterizing the sum of two cubes}, \emph{J. Integer Seq.} \textbf{6} (2003), Article 03.4.6.
\bibitem{er} N. D. Elkies and N. F. Rogers, \href{https://arxiv.org/abs/math/0403116}{Elliptic curves \(x^3+y^3=k\) of high rank}, arXiv:math/0403116 (2004).
\bibitem{erdos} Erd\H{o}s Problems, \href{https://www.erdosproblems.com/829}{Problem 829}, online problem collection.
\bibitem{eis} G. Everest, P. Ingram, and S. Stevens, \href{https://arxiv.org/abs/math/0703553}{Primitive divisors on twists of the Fermat cubic}, arXiv:math/0703553 (2007).
\bibitem{hb} D. R. Heath-Brown, \href{https://doi.org/10.4064/aa-79-1-17-30}{The density of rational points on cubic surfaces}, \emph{Acta Arith.} \textbf{79} (1997), 17--30.
\bibitem{hv} H. A. Helfgott and A. Venkatesh, \href{https://arxiv.org/abs/math/0405180}{Integral points on elliptic curves and 3-torsion in class groups}, \emph{J. Amer. Math. Soc.} \textbf{19} (2006), 527--550.
\bibitem{hollerbach} U. Hollerbach, \href{https://oeis.org/A003825/a003825.html}{Taxi, Taxi!} Tables of equal sums of two cubes, OEIS archive.
\bibitem{ks} P. Koymans and A. Smith, \href{https://arxiv.org/abs/2405.09311}{Sums of rational cubes and the \(3\)-Selmer group}, arXiv:2405.09311 (2024).
\bibitem{projection} OpenAI, \href{https://cdn.openai.com/pdf/ten-proofs-oai.pdf}{Ten advances in mathematics and theoretical computer science}, Chapter 2, 2026.
\bibitem{selmer} E. S. Selmer, \href{https://doi.org/10.1007/BF02395746}{The Diophantine equation \(ax^3+by^3+cz^3=0\)}, \emph{Acta Math.} \textbf{85} (1951), 203--362.
\bibitem{silverman-family} J. H. Silverman, Heights and the specialization map for families of abelian varieties, \emph{J. Reine Angew. Math.} \textbf{342} (1983), 197--211.
\bibitem{silverman-taxi} J. H. Silverman, \href{https://sites.math.rutgers.edu/~tunnell/courses/574/574-S19/taxi.pdf}{Taxicabs and sums of two cubes}, \emph{Amer. Math. Monthly} \textbf{100} (1993), 331--340.
\bibitem{silverman} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, second edition, Springer, 2009.
\bibitem{st-book} J. H. Silverman and J. T. Tate, \href{https://doi.org/10.1007/978-3-319-18588-0}{Rational Points on Elliptic Curves}, second edition, Springer, 2015.
\bibitem{stewart95} C. L. Stewart, \href{https://uwaterloo.ca/pure-mathematics/sites/default/files/uploads/documents/cms-conf-proc-1995_0.pdf}{Thue equations and elliptic curves}, \emph{CMS Conf. Proc.} \textbf{15} (1995).
\bibitem{stewart08} C. L. Stewart, \href{https://doi.org/10.1093/imrn/rnn040}{Cubic Thue equations with many solutions}, \emph{Int. Math. Res. Not.} (2008), rnn040.
\bibitem{st} C. L. Stewart and J. Top, \href{https://doi.org/10.1090/S0894-0347-1995-1290234-5}{On ranks of twists of elliptic curves and power-free values of binary forms}, \emph{J. Amer. Math. Soc.} \textbf{8} (1995), 943--973.
\bibitem{wz} H. Wu and L. Zhu, \href{https://arxiv.org/abs/2611.29541}{Rank-two twists of the Fermat cubic with \(3\)-primary Tate--Shafarevich group \((\Z/3\Z)^{2m}\)}, arXiv:2611.29541 (2026).
\bibitem{yu} Y. Yu, \href{https://doi.org/10.5281/zenodo.24738550}{Erd\H{o}s problem 829: a quadratic-character rank bound and a separating family for sums of two cubes}, Zenodo preprint (2026).
\end{thebibliography}
\end{document}